\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\hs}[1]{\left\|#1\right\|_{\mathrm{HS}}}

\title{Sharp commutator remainders for refined BMV word means}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 10, 2026 \quad (version 3)}
\begin{document}
\maketitle
\begin{center}\small\href{https://doi.org/10.5281/zenodo.25042327}{doi:10.5281/zenodo.25042327}\end{center}
\begin{abstract}
We compare the mean trace of words with \(n\) copies of a positive definite
matrix \(A\) and \(q\) copies of a positive semidefinite matrix \(B\) with the
balanced product \(\Tr[(A^{n/q}B)^q]\). When \(A\) has at most two eigenvalues,
we obtain sharp two-sided squared-commutator estimates for every \(n\ge1\)
and \(q\ge2\), with no restriction on spectral multiplicities.
Using the planar pinching measure of Dinh, Le and Vuong, we represent
the balanced product, the word mean and the clustered trace by three
scalar power means. Their differences give the exact dependence on
the two spectral values and the sharp upper weight.
For \(q=4\) and unrestricted spectra, a rational Gram certificate for
the cubic term after deletion proves the sharp lower bound at \(n=3\),
completing the cases \(1\le n\le4\) begun in version 2.
\end{abstract}

\section{The word mean and the balanced product}
For finite Hermitian matrices \(A>0\), \(B\ge0\), let
\(W_{n,q}(A,B)\) denote the arithmetic mean of the ordinary traces of the
\(\binom{n+q}{q}\) linear words in \(n\) letters \(A\) and \(q\) letters \(B\).
Reversal pairs conjugate traces, so this mean is real. We study its distances
above the balanced product and below the clustered trace,
\[
 D_{n,q}=W_{n,q}(A,B)-\Tr[(X^{1/q}B)^q],\qquad
 U_{n,q}=\Tr(XB^q)-W_{n,q}(A,B),\qquad X=A^n.
\]
The first distance measures the error incurred when the \(q\) occurrences of
\(B\) are equally spaced among fractional powers of \(A\). The clustered
comparison can fail for general positive matrices \cite{counter}.
We write \(L=\log X\), \(m=\lambda_{\min}(B)\), \(M=\lambda_{\max}(B)\),
and \(\|\cdot\|_{\rm HS}\) for the unnormalized Hilbert--Schmidt norm. Set
\[
 R_- =m^{q-2}\hs{X^{1/4}[L,B]X^{1/4}}^2,\qquad
 R_+ =M^{q-2}\hs{X^{1/2}[L,B]}^2
\]
with \(m^0=M^0=1\).

\begin{theorem}[Two spectral values]\label{thm:binary}
Let \(A>0,\ B\ge0\) be finite complex Hermitian matrices, and suppose that \(A\)
has at most two distinct eigenvalues. For integers \(n\ge1,\ q\ge2\),
\begin{align}
 c_{n,q}R_- \le D_{n,q}\le c_{n,q}R_+,\qquad
 &c_{n,q}=\frac{(q-1)(n+q)}{24n}, \label{eq:binaryD}\\
 u_{n,q}R_- \le U_{n,q}\le u_{n,q}R_+,\qquad
 &u_{n,q}=\frac{q(q-1)(n-1)}{24n}. \label{eq:binaryU}
\end{align}
For each fixed bidegree the positive constants are optimal on both sides,
already for \(2\times2\) positive definite matrices. For \(B>0\), each
gap with positive coefficient vanishes exactly when \(A\) and \(B\) commute.
For \(n=1\) the clustered gap is identically zero.
\end{theorem}

\begin{theorem}[Four occurrences without a spectral restriction]\label{thm:quartic}
For finite complex Hermitian \(A>0,\ B\ge0\), if \(1\le n\le4\) is an integer, then
\[
 D_{n,4}\ \ge\ \frac{n+4}{8n}\,m^2\hs{X^{1/4}[L,B]X^{1/4}}^2 .
\]
The constants \(5/8,3/8,7/24,1/4\), respectively, are optimal.
\end{theorem}

H\"agele proved the qualitative product bound for \(q=2\) in every dimension
and for all bidegrees in dimension two \cite[Theorem 1.2]{haegele}.
An earlier theorem of Furuichi, Kuriyama and Yanagi gives the balanced and
clustered comparisons for individual exponent vectors in dimension two
\cite[Theorem 2.2]{furuichi}. For
two spectral values of \(A\), Ma and Zhang proved it at \(q=3\) for every
\(n\) \cite[Corollary 4]{mazhang}. The four-copy theorem in
\cite{omega4spec} allows spectrum contained in \(\{0,r,t\}\) for \(0<r<t\),
with arbitrary multiplicities and first degree. In particular it covers
\(\{r,t\}\), also by adjoining a zero block to both matrices. We obtain the balanced comparison for all \(q\), including \(q\ge5\),
as a specialization of the positive pinching measure and evaluate its sharp remainder. For the unrestricted case \((4,4)\)
the grouped \((4,3)\) comparison and the ordinary \((4,4)\) comparison
serve different roles in the proof of Theorem~\ref{thm:quartic}.
For \(n=3\) we give a rational certificate for the cubic deletion term.
Complementing the cases \(n=1,2,4\) in version 2 \cite{peiv2}, it
completes the first four degrees. The unrestricted weighted quartic
estimate remains open here for \(n\ge5\).

Version 1 \cite{pei} isolated the sharp two-occurrence
contribution after subtracting \(mI\) from \(B\). For two spectral values we
can also compute a scalar integral controlling the full gap. Dinh, Le and
Vuong give a positive measure for polynomial word means after spectral
pinching \cite[Theorem 3.1 and Proposition 4.1, (21)--(22)]{dlv}.
We apply their formula to a projection and sum it for the balanced product.
The clustered comparison, its commutator estimates and monotonicity in \(n\)
likewise follow from their formula and its first marginal
\cite[Proposition 7, (13)]{dhl}. Section~\ref{sec:binary} gives the
specialization, together with a direct proof of product positivity by
classical BMV. Section~\ref{sec:deletion} treats the unrestricted quartic
and the other cases from \cite{pei}. The final section gives the corresponding
exponential comparison.

\section{Three scalar means from a spectral projection}\label{sec:binary}
Suppose \(X=xQ+yP\) where \(0<x<y\), \(P+Q=I\) and \(PQ=0\).
The case of scalar \(X\) is immediate. For \(0\le t\le1\) write
\[
 K_r(t)=\big((1-t)x^r+ty^r\big)^{1/r}\quad (r\ne0),\qquad
 B_0=PBP+QBQ,\qquad v=\Tr(PBQB)=\hs{PBQ}^2.
\]
Dinh, Le and Vuong associate to \(P,B\) a positive measure \(\zeta\) on
\([0,1]\times[m,M]\) such that for all integers \(j\ge0\) and \(q\ge2\),
\begin{equation}
 W_{j,q}(P,B)-\Tr(P^jB_0^q)
  =q(q-1)\int t^j b^{q-2}\,d\zeta(t,b). \label{eq:moment}
\end{equation}
Here \(P^0=I\). This is \cite[Proposition 4.1, (21)]{dlv} with the
ordinary trace. The first marginal is \(v\,dt\), the projection case of
\cite[Proposition 7, (13)]{dhl} after undoing trace normalization.
It also follows directly from \eqref{eq:moment} at \(q=2\).
Rooting a word at one of its two \(B\)'s leaves a uniformly chosen
gap in \(\{0,\ldots,j\}\). For \(j\ge1\) only the two endpoint gaps
contribute to the pinching difference, each with trace excess \(v\). For \(j=0\) the difference is \(2v\). Thus the marginal has moments
\(v/(j+1)\), which determine it on \([0,1]\).

\begin{lemma}\label{lem:kernels}
Subtract the common pinched trace \(\Tr(XB_0^q)\) from each of the following
terms. The resulting differences are
\[
\begin{array}{c|c}
\text{trace} & \text{difference}\\ \hline
\Tr[(X^{1/q}B)^q] & q(q-1)\int K_{-1/q}(t)b^{q-2}\,d\zeta\\
W_{n,q}(X^{1/n},B) & q(q-1)\int K_{1/n}(t)b^{q-2}\,d\zeta\\
\Tr(XB^q) & q(q-1)\int K_1(t)b^{q-2}\,d\zeta .
\end{array}
\]
\end{lemma}
\begin{proof}
Substitute \(X^{1/n}=x^{1/n}I+(y^{1/n}-x^{1/n})P\) into the word mean.
After the scalar factors are erased, the surviving letters are in uniform
relative order. The binomial sum of \eqref{eq:moment} gives \(K_{1/n}\).
Taking \(n=1\) gives \(K_1\).

For the balanced product set \(s=1-(x/y)^{1/q}\), so that
\(X^{1/q}=x^{1/q}(I-sP)^{-1}\). Expanding all \(q\) resolvents gives
\[
 \Tr[(X^{1/q}B)^q]
 =x\sum_{j\ge0}\binom{j+q-1}{q-1}s^j W_{j,q}(P,B).
\]
Indeed the terms of total degree \(j\) are indexed by the weak compositions
of \(j\) into \(q\) parts. Marking a uniformly chosen \(B\) in a linear word
and reading the cyclic gaps gives the uniform law on these compositions:
each gap vector allows \(j+q\) root positions \cite[Lemma 3]{haegele}.
This counting includes periodic words. Subtract the same expansion with
\(B_0\) and apply \eqref{eq:moment}. Since \(s<1\), the polynomial growth
of the binomial coefficients permits termwise integration. The series
sums to \(x(1-st)^{-q}=K_{-1/q}(t)\).
\end{proof}

Power-mean monotonicity gives \(K_{-1/q}\le K_{1/n}\le K_1\) pointwise.
It also shows \(W_{n,q}(X^{1/n},B)\) is nonincreasing in \(n\) with \(X,B,q\)
fixed. As \(n\to\infty\), \(K_{1/n}\) tends to \(x^{1-t}y^t\). Qualitative comparisons extend
to singular \(A\) by continuity. The logarithmic estimates are stated for \(A>0\).

\paragraph{An alternative proof of the balanced comparison.}
For exchangeable nonnegative spacings \(V_1,\ldots,V_q\) summing to one,
expand \(\mathbb E\Tr(X^{V_1}B\cdots X^{V_q}B)\) in \(P,Q\).
Terms with \(k\) visits to \(P\) have a common expected scalar multiplier
\(\mathbb E[x^{1-T_k}y^{T_k}]\), where \(T_k=\sum_{i=1}^k V_i\).
Their total trace weight is the coefficient of \(z^k\) in
\(\Tr[(B^{1/2}QB^{1/2}+zB^{1/2}PB^{1/2})^q]\), by cyclicity.
Each coefficient is nonnegative by the polynomial BMV theorem
\cite{liebseiringer,stahl}. Take \(V\) uniform on the weak compositions
of \(n\) divided by \(n\) to obtain the word mean. Jensen's inequality
at \(\mathbb ET_k=k/q\) gives the balanced product and the endpoint chord
gives the clustered trace. The binary assumption allows these aggregated
weights to have a sign even when individual cyclic products are complex.

\paragraph{Exact spectral factors and sharp constants.}
For a nonnegative kernel difference \(J(t)\) in Lemma~\ref{lem:kernels},
the associated trace gap is between
\begin{equation}
 q(q-1)m^{q-2}v\int_0^1 J(t)\,dt
 \quad\text{and}\quad
 q(q-1)M^{q-2}v\int_0^1 J(t)\,dt.                 \label{eq:squeeze}
\end{equation}
The bounds are sharp even with \(x,y\) fixed. Take \(B=I+\epsilon\mathbf1\mathbf1^*\)
in dimension two. As \(\epsilon\downarrow0\), the two bounds divided by \(v>0\)
have the same limit. The integral thus retains the spectral separation exactly.
Let \(Z\) be uniform on \(\{0,1\}\), \(T\) on \(\{0,1/n,\ldots,1\}\)
and \(S\) on \(\{1/q,\ldots,(q-1)/q\}\). Write
\(\ell=\log(y/x)\) and \(f(t)=x^{1-t}y^t\). Integration of a power of an
affine function gives
\[
 \int_0^1 K_1=\mathbb Ef(Z),\qquad
 \int_0^1 K_{1/n}=\mathbb Ef(T),\qquad
 \int_0^1 K_{-1/q}=\mathbb Ef(S).
\]
For example the middle integral is
\((y^{1+1/n}-x^{1+1/n})/((n+1)(y^{1/n}-x^{1/n}))\). Factoring the difference of powers gives the grid average. For the negative exponent,
the antiderivative gives the interior grid by the same factorization.

The three laws satisfy \(S\preceq_{\rm cx}T\preceq_{\rm cx}Z\), where
\(\preceq_{\rm cx}\) means comparison of expectations of convex functions.
Choose a uniform rank \(J\) from \(1,\ldots,q-1\) among \(q-1\) independent
uniform points on \([0,1]\). The selected point \(U\) is uniform and has
conditional mean \(J/q\). Conditional on \(U\), a binomial fraction with
parameters \(n,U\) has mean \(U\) and its unconditional law is that of \(T\).
A Bernoulli variable of conditional mean \(T\) then has law \(Z\).
The three variances in that order are
\[
 \operatorname{Var}S=\frac{q-2}{12q},\qquad
 \operatorname{Var}T=\frac{n+2}{12n},\qquad
 \operatorname{Var}Z=\frac14.
\]

By reflection symmetry we may replace \(f\) in each expectation by
\(g(t)=\sqrt{xy}\cosh((t-\tfrac12)\ell)\). Its second derivative lies
between \(a=\sqrt{xy}\,\ell^2\) and \(b=(x+y)\ell^2/2\).
For two of the ordered laws, the gap in expectations of \(g\) is between
\(a/2\) and \(b/2\) times their variance difference by convex order applied to
\(g(t)-at^2/2\) and \(bt^2/2-g(t)\).
In the decomposition \(Q\oplus P\) the only commutator blocks are the
two off-diagonal ones, so
\[
 \hs{X^{1/4}[L,B]X^{1/4}}^2=2\sqrt{xy}\,\ell^2v,\qquad
 \hs{X^{1/2}[L,B]}^2=(x+y)\ell^2v.
\]
Substituting in \eqref{eq:squeeze} gives \eqref{eq:binaryD} and
\eqref{eq:binaryU} with the displayed constants. The upper norm retains
the two individual spectral weights, which can improve the estimate
\(\|X\|\hs{[L,B]}^2\).

For sharpness let \(X=\operatorname{diag}(1,e^h)\),
\(B=I+h\mathbf 1\mathbf 1^*\) in dimension two, and \(h\downarrow0\).
Both ratios \(R_+/R_-\) and \(M/m\) tend to one. Thus each positive
coefficient is approached in both inequalities, since the same gap lies
between its two normalizations. This also gives sharpness on every
unrestricted bidegree below. For \(B>0\) a strictly positive lower
coefficient forces commutation at equality.

\section{Deleting scalar occurrences}\label{sec:deletion}
Without a restriction on the spectrum of \(A\), a two-occurrence term still
controls the gap whenever the other terms of a scalar deletion expansion
are nonnegative. We recall the general expansion from \cite{pei}.
Write \(B=mI+C\), with \(C\ge0\). The terms containing exactly \(j\) copies of
\(C\) on the word-mean side have common factor \(\binom qj m^{q-j}\). Their normalized mean is \(W_{n,j}(A,C)\).
Indeed, the relative order of surviving labeled letters in a uniform
permutation remains uniform when \(q-j\) selected \(B\) labels are erased.
For \(j\ge1\), the two normalized coefficients, from the word mean and from the
trace power, are expectations of
\[
 F_j(t)=\Tr(X^{t_1}C\cdots X^{t_j}C).
\]
Their arguments have laws \(t=N/n\) and \(t=G/q\), respectively, where \(N\)
is uniform on weak compositions of \(n\) into \(j\) parts and \(G\) is uniform
on positive compositions of \(q\) into \(j\) parts. For the first assertion,
root a linear word at a uniformly marked occurrence of \(C\). The root position and the cyclic gaps determine the marked word. Every gap
vector has \(n+j\) possible root positions. For the trace power, choose a
uniform \(j\)-subset of the \(q\) cyclic slots and root the gaps at a uniformly
marked chosen slot. Every positive gap vector has \(q\) possible roots.
The zero-occurrence and one-occurrence coefficients agree.

\begin{lemma}\label{lem:gaps}
For every real convex function \(f\) on the simplex with \(j\) coordinates,
\(\mathbb E f(N/n)\ge\mathbb E f(G/q)\).
\end{lemma}
\begin{proof}
Sort \(q-1\) independent uniform points of \([0,1]\), choose a uniform subset
of \(j-1\) ranks, and let \(Z\) be the spacings between the selected points and
the endpoints. The original \(q\) spacings have a constant joint density on
the simplex, by changing variables from the ordered points. In particular
each has expectation \(1/q\). Hence the conditional mean of \(Z\) given the
selected ranks is their vector of successive rank gaps divided by \(q\), with
law \(G/q\). Without conditioning, the selected points have the law of the
order statistics of \(j-1\) independent uniforms. Indeed, conditional on
the full labeled sample, the selected ranks pick a uniform subset of its
labels. Add \(n\) further independent uniform points and count them in the
spacings of \(Z\). The resulting count vector has mean \(nZ\) conditional on
\(Z\) and law \(N\) unconditionally, by uniformity of the positions of the
separating points in the joint order. Two conditional Jensen inequalities
give the claim.
\end{proof}

Write \(x_i\) for the eigenvalues of \(X\). At \(j=2\), after symmetrizing the
two ordered indices, the difference is
\[
 \sum_{i,l}|C_{il}|^2\sqrt{x_i x_l}\,
 \left(\mathbb E\cosh((T-\tfrac12)\ell_{il})
       -\mathbb E\cosh((S-\tfrac12)\ell_{il})\right),
 \qquad \ell_{il}=\log(x_i/x_l),
\]
where \(T\) is uniform on \(0,1/n,\ldots,1\) and \(S\) on
\(1/q,\ldots,(q-1)/q\). The function
\(t\mapsto\cosh((t-\tfrac12)\ell)-\tfrac12(t-\tfrac12)^2\ell^2\) is convex.
Using Lemma~\ref{lem:gaps} with this function gives a lower bound for the
bracket of \(\tfrac12\ell_{il}^2(\operatorname{Var}T-\operatorname{Var}S)\).
Here
\[
 \operatorname{Var}T=\frac{n+2}{12n},\qquad
 \operatorname{Var}S=\frac{q-2}{12q}.
\]
Multiplication by \(\binom q2m^{q-2}\) shows that the two-occurrence
contribution to \(D_{n,q}\) is at least \(c_{n,q}R_-\).
For later use, the opposite curvature estimate on each bracket inserts
the factor \(\cosh(\ell_{il}/2)\), since
\(\ell_{il}^2\cosh(\ell_{il}/2)\) bounds the second derivative from above.
Since \(\sqrt{x_ix_l}\cosh(\ell_{il}/2)=(x_i+x_l)/2\), the upper
two-occurrence bound is
\(c_{n,q}m^{q-2}\hs{X^{1/2}[L,B]}^2\).

\paragraph{The quartic residual.}
For \(q=4\) put \(T=A^{n/4}\). The normalized term with three surviving
\(C\)'s in the balanced product is \(F=\Tr(T^2CTCTC)\), since the
three cyclic gaps are \(2,1,1\) up to rotation. Define
\[
 G=\Tr(C^2T^2CT^2),\qquad H_0=\Tr(C^3T^4).
\]
We first show \(F\le G\). For positive definite \(C,T\) set
\(P_0=C^{1/2}T^2C^{1/2}\), \(N=C^{1/2}TC^{1/2}\).
Then \(NP_0^{-1}N=C\), \(F=\Tr(P_0N^2)\) and \(G=\Tr(P_0^2 C)\).
In an eigenbasis of \(P_0\) with eigenvalues \(p_i\), pairing the
\((i,j)\) and \((j,i)\) summands gives
\[
 G-F=\sum_{i<j}|N_{ij}|^2
 \frac{(p_i+p_j)(p_i-p_j)^2}{p_i p_j}\ge0.
\]
Continuity includes \(C=B-mI\), which can be singular.
Similarly, in a \(C\)-eigenbasis with eigenvalues \(c_i\),
\[
 H_0-G=\sum_{i<j}(c_i-c_j)(c_i^2-c_j^2)|(T^2)_{ij}|^2\ge0.
\]

For \(n=1\) the cubic word mean is \(H_0\). For \(n=2\) it is
\((H_0+G)/2\), by the four equally likely cyclic gaps between the two
\(A=T^2\) factors. These estimates give \(W_{n,3}(A,C)\ge F\).
For the quartic term with \(n=1\), the Araki--Lieb--Thirring (ALT)
inequality gives \(\Tr[(TC)^4]\le\Tr(AC^4)=W_{1,4}(A,C)\).
For \(n=2\), in a \(C\)-eigenbasis the five gap terms of \(W_{2,4}\) have
weights \(|A_{ij}|^2 c_i^k c_j^{4-k}\), \(0\le k\le4\).
Reflection and the arithmetic--geometric mean inequality bound their
average below by \(|A_{ij}|^2c_i^2c_j^2\). Hence
\[
 W_{2,4}(A,C)\ge\Tr[(AC^2)^2]\ge\Tr[(A^{1/2}C)^4],
\]
where the last inequality is ALT \cite[Lemma 2]{haegele}. The proof
at these two bidegrees uses only the displayed finite sums and ALT.

For \(n=4\) we use two prior all-dimensional theorems for positive
semidefinite inputs. The grouped \((4,3)\) theorem
\cite[\texttt{grouped43\_all}]{grouped43}, applied with its variables
\(R=C\) and \(C=A\), gives \(W_{4,3}(A,C)\ge G\). The \((4,4)\)
product theorem \cite[\texttt{product\_bound44}]{product44} gives
\(W_{4,4}(A,C)\ge\Tr[(AC)^4]\). The denominators in the two word
averages are \(35\) and \(70\), respectively. Both higher deletion
terms are therefore nonnegative. Keeping only the two-occurrence term
proves the \(n=4\) case of Theorem~\ref{thm:quartic}.

\paragraph{The cubic deletion at \(n=3\).}
Write the eigenvalues of \(A^{1/4}\) as \(a_i>0\). The composition
formula for \(W_{3,3}(A,C)\) has ten equally weighted terms.
In this basis, cyclic rotation of the indices in \(F=\Tr(T^2CTCTC)\)
gives
\begin{equation}
 10\big(W_{3,3}(A,C)-F\big)
 =\sum_{i,j,k} C_{ij}C_{jk}C_{ki}\,\Delta(a_i,a_j,a_k),
 \label{eq:cubic-cycles}
\end{equation}
where
\[
 \Delta(c,x,y)=\sum_{\substack{h+i+j=3\\h,i,j\ge0}} c^{4h}x^{4i}y^{4j}
 -\frac{10}{3}\big(c^6x^3y^3+c^3x^6y^3+c^3x^3y^6\big).
\]
Prior proofs use positive semidefinite centered kernels for cubic walk
sums \cite{kernel43}. For the present deletion term we express \(\Delta\) as a
cyclic average of kernels positive semidefinite in their two sample arguments.

Let \(I_{10}=(3,4,5,6,7,8,10)\), \(I_{12}=(5,6,7,8,9,10,12)\)
and \(v_d(c,x)=(c^{d-i}x^i-c^d)_{i\in I_d}\) for \(d=10,12\).
Define \(g_d(c,x,y)=v_d(c,x)^{\mathsf T}H_dv_d(c,y)\), with the two
matrices given in Appendix~\ref{sec:certificate}. They satisfy \(H_d\ge0\) and
\begin{equation}
 \Delta(c,x,y)=\frac13\sum_{\rm cyc}
 \frac{g_{10}(c,x,y)+g_{12}(c,x,y)/(x^4+y^4)}
 {(c^4+x^4)(c^4+y^4)} . \label{eq:gram}
\end{equation}
For fixed \(c\), the samples of each \(g_d\) form a Gram matrix. The
Cauchy kernel \((x^4+y^4)^{-1}=\int_0^\infty e^{-t x^4}e^{-t y^4}\,dt\)
is positive semidefinite. The Schur product theorem and the two
diagonal factors show that the summand with center \(c\), denoted
\(K_c(x,y)\), is a positive semidefinite kernel. Cyclic relabeling in
\eqref{eq:cubic-cycles} makes the three centered contributions equal.
For each \(i\), let \(u=(C_{ji})_j\). Its contribution is
\[
 u^*\left(C\circ[K_{a_i}(a_j,a_k)]_{j,k}\right)u\ge0 ,
\]
again by the Schur product theorem. This proves \(W_{3,3}(A,C)\ge F\)
for \(A>0\), including the singular residual \(C=B-mI\). Continuity in \(A\)
also gives this cubic comparison for \(A\ge0\).

For the term with four surviving occurrences, exchanging the factors in
the ordinary \((4,3)\) product inequality \cite[\texttt{E43\_all}]{kernel43} yields
\[
 W_{3,4}(A,C)=W_{4,3}(C,A)
 \ge\Tr[(C^{4/3}A)^3]\ge\Tr[(A^{3/4}C)^4].
\]
The last step is ALT, first for invertible \(C\) and then by continuity.
Together with \eqref{eq:cubic-cycles}, this proves the \(n=3\) case of
Theorem~\ref{thm:quartic}.

The grouped intermediate bound \(W_{n,3}(A,C)\ge G\) fails for every
\(n\ge5\). For two rank-one projections with squared overlap \(t\), we
have \(G=t^2\) and \(F=t^3\). Of the \(\binom{n+2}{2}\) weak
three-part compositions, \(3,3(n-1),\binom{n-1}{2}\) have one, two,
and three positive parts. Their traces are \(t,t^2,t^3\), giving
\[
 W_{n,3}(A,C)-G=
 \frac{t(1-t)}{\binom{n+2}{2}}\left(3-\binom{n-1}{2}t\right).
\]
Take \(t=16/25\) and perturb \(A\) to a positive definite matrix to
retain strict negativity. These same projections have \(W_{n,3}\ge F\).

\paragraph{Other spectra and word counts.}
For completeness we retain the remaining scope proved in \cite{pei}.
\begin{theorem}\label{thm:other}
Let \(A>0,\ B\ge0\) be finite complex Hermitian matrices.
The lower estimate \eqref{eq:binaryD} holds under each of the following conditions.
\begin{enumerate}
\item \(q=2\), with arbitrary \(n\).
\item \(q=3\), and either \(n\le10\) or \(A\) has at most three distinct eigenvalues.
\item \(q\ge2\), and \(B\) is real and entrywise nonnegative in some
orthonormal eigenbasis of \(A\).
\end{enumerate}
The upper estimate in \eqref{eq:binaryD} also holds in cases 1 and 2.
\end{theorem}
In case 3, subtracting \(mI\) preserves entrywise nonnegativity, since
\(C\ge0\) has nonnegative diagonal entries. The integrand \(F_j\) is a
sum of exponentials of linear functions with nonnegative coefficients,
by expanding each cyclic product of entries in that eigenbasis.
It is convex, so Lemma~\ref{lem:gaps} gives a nonnegative difference
at each \(j\). In case 2 the full cubic residual is nonnegative for
\(A,C\). This is the three-spectrum theorem \cite{omega} or the
unrestricted theorem in degrees \(3\le n\le10\) \cite{omegatracial}.
For \(n=1,2\) the comparison follows after exchanging the factors
and applying ALT to the one- or two-copy comparison
\cite[Theorem 1.2 and Lemma 2]{haegele}, with singular inputs obtained
by continuity. Above degree ten, the cited unrestricted tracial theorem
requires an extra kernel-positivity hypothesis. Case 1 has only the
two-occurrence difference.
For the upper bound in case 2 write \(B=MI-C\) with \(C\ge0\).
The cubic difference at \(C\) is then subtracted from \(3M\) times
the two-occurrence difference. The upper curvature estimate for the latter
proved above gives \(c_{n,3}R_+\). Case 1 uses the same
upper estimate directly.
\section{The exponential comparison}
For finite Hermitian \(H,K\) put \(h_-=\lambda_{\min}(H)\),
\(h_+=\lambda_{\max}(H)\), with analogous definitions for \(k_\pm\), and
\[
 T_r(H,K)=\Tr[(e^{H/r}e^{K/r})^r],\qquad
 E_\pm=e^{h_\pm+k_\pm}\hs{[H,K]}^2.
\]
The power is defined by similarity to a positive definite matrix.
The trace-power refinement of Golden--Thompson is due to Friedland and
So \cite{friedlandso,carlenlieb}. We recall the quantitative form from
\cite{pei}, with its dyadic proof below. Kumar and Meka's fourth-derivative
comparison also implies the \(r=1\) bounds \cite[Theorem 9 and Lemma 3]{kumarmeka}.
\begin{theorem}\label{thm:gt}
For every real \(r\ge1\) we have
\[
 (24r^2)^{-1} E_-\ \le\ T_r(H,K)-\Tr e^{H+K}\ \le\ (24r^2)^{-1} E_+.
\]
Both constants are optimal.
\end{theorem}

\begin{corollary}\label{cor:exponential}
Let \(A=e^{H/n}\), \(B=e^{K/q}\) with \(n\ge1,\ q\ge2\), and write
\(W=W_{n,q}(A,B)\). If either \(A\) or \(B\) has at most two eigenvalues,
then
\begin{align*}
 \frac{n+q-1}{24nq} E_- &\le W-\Tr e^{H+K}\le \frac{n+q-1}{24nq}E_+,\\
 \frac{(n-1)(q-1)}{24nq} E_- &\le \Tr(e^He^K)-W\le \frac{(n-1)(q-1)}{24nq} E_+ .
\end{align*}
The first lower estimate also holds under Theorem~\ref{thm:quartic} or
any condition of Theorem~\ref{thm:other}, and its upper estimate under
conditions 1 or 2 there. Each positive coefficient is optimal.
\end{corollary}
In the orientation of Theorem~\ref{thm:binary}, the product comparator is
\(T_q\). If only \(B\) has the spectral restriction, exchanging the factors
and counts gives \(W\ge T_n\) for \(n\ge2\), and \(W=T_1\) for \(n=1\).
Trace-power monotonicity gives \(T_n\ge T_q\) when \(n\le q\)
\cite[Lemma 2]{haegele}. For \(n>q\) it gives \(T_n\le T_q\), so exchange alone supplies the \(T_n\) comparator. Both the exponential
and the clustered comparisons are symmetric under this exchange.

\paragraph{Proof of Theorem~\ref{thm:gt}.}
Let \(M=XY\) for \(X,Y>0\). Write \(m_0\) for the product of their
smallest eigenvalues and \(m_1\) for the product of their largest eigenvalues.
Every eigenvalue \(\lambda_i\) of \(M\) is real and at least \(m_0\), by
comparison of \(Y^{1/2}XY^{1/2}\) with \(m_0 I\). Every singular value \(s_i\)
is also at least \(m_0\), by the lower norm bounds for both factors.
The vector \((\log\lambda_i^2)_i\) is majorized by \((\log s_i^2)_i\).
For decreasing order, the product of the first \(j\) eigenvalues is the
spectral radius of the \(j\)th exterior power of \(M\), bounded by its norm
\(\prod_{i=1}^j s_i\). At full dimension the products agree.

For \(r\ge1\), the scalar function
\(f(u)=e^{ru}-r^2m_0^{2r-2}e^u\) is convex on \(u\ge2\log m_0\), since
\(f''(u)=r^2e^u(e^{(r-1)u}-m_0^{2r-2})\ge0\).
The majorization inequality for \(f\) gives
\begin{align}
 \Tr[(M^*M)^r]-\Tr(M^{2r})
 &\ge r^2m_0^{2r-2}\big(\Tr(M^*M)-\Tr(M^2)\big) \notag\\
 &=\tfrac12 r^2m_0^{2r-2}\hs{[X,Y]}^2. \label{eq:dyadic}
\end{align}
For the upper bound, all the log squared eigenvalues and singular values
are at most \(2\log m_1\). The function
\(u\mapsto r^2m_1^{2r-2}e^u-e^{ru}\) is convex there, so the same majorization
gives the opposite inequality with \(m_1\) in place of \(m_0\).
The commutator identity follows by expanding the squared norm of \(M-M^*\),
using \(\Tr M^2\in\mathbb R\). Dinh and Le's positive log-spectral remainders
\cite[Theorem 5 and Proposition 10]{dinhle} give a related description of the
Araki--Lieb--Thirring gap and recover the commutator identity at the quadratic
step. Here the convex subtraction compares the power-\(r\) gap directly
with that quadratic gap.

Set \(X=e^{H/(2r)}\) and \(Y=e^{K/(2r)}\).
Since \(M^*M=Y X^2Y\) is similar to \(X^2Y^2\), the left side of
\eqref{eq:dyadic} is \(T_r-T_{2r}\).
For any Hermitian \(D\), any matrix \(Z\), and \(s>0\), the scalar mean-value
bound in an eigenbasis of \(D\) gives
\begin{equation}
 s e^{s\lambda_{\min}(D)}\hs{[D,Z]}\ \le\
 \hs{[e^{sD},Z]}\ \le\ s e^{s\lambda_{\max}(D)}\hs{[D,Z]}. \label{eq:diff}
\end{equation}
Apply \eqref{eq:diff} twice with \(s=1/(2r)\). Combining the two scalar
derivative bounds with \(m_0=e^{(h_-+k_-)/(2r)}\) and
\(m_1=e^{(h_++k_+)/(2r)}\) gives
\[
 \frac{e^{h_-+k_-}}{32r^2}\hs{[H,K]}^2
 \ \le\ T_r-T_{2r}\ \le\ \frac{e^{h_++k_+}}{32r^2}\hs{[H,K]}^2 .
\]
The positive matrix \(e^{H/(2u)}e^{K/u}e^{H/(2u)}\) equals
\(I+(H+K)/u+O(u^{-2})\). Its \(u\)th power therefore tends to \(e^{H+K}\).
Summing the step over \(u=r2^j\) proves the inequalities in Theorem~\ref{thm:gt}.
For sharpness take \(H=t\operatorname{diag}(1,-1)\),
\(K=t\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
and let \(t\downarrow0\). Then \(E_->0\) and \(E_+/E_-\to1\).

For Corollary~\ref{cor:exponential}, \eqref{eq:diff} with \(D=K,s=1/q\)
and the extreme eigenvalues of \(X=e^H\) give
\[
 q^{-2}E_-\le R_-,\qquad R_+\le q^{-2}E_+ .
\]
Add Theorem~\ref{thm:gt} at \(r=q\) to the relevant product estimates.
The resulting coefficient is \(c_{n,q}/q^2+1/(24q^2)=(n+q-1)/(24nq)\).
The clustered coefficient is \(u_{n,q}/q^2=(n-1)(q-1)/(24nq)\).
Both are symmetric in the counts, and for \(n=1\) the clustered gap
vanishes while \(W=T_1\). This proves the exchanged bounds and leaves
the sharpness to the same two-dimensional squeeze. The chosen \(K\)
also gives entrywise nonnegative \(B\) in the eigenbasis of \(A\).

\appendix
\section{Rational certificate for the cubic deletion}\label{sec:certificate}
In the coordinate orders \(I_{10},I_{12}\) of Section~\ref{sec:deletion},
the nonzero blocks used in \eqref{eq:gram} are
{\setlength{\arraycolsep}{2.3pt}\small
\[
 4H_{10}=\begin{pmatrix}
4&0&-5&-1&3&1&-2\\
0&86&-9&-65&9&-42&-3\\
-5&-9&48&-34&-3&13&-10\\
-1&-65&-34&232&-75&-60&30\\
3&9&-3&-75&92&16&-42\\
1&-42&13&-60&16&80&0\\
-2&-3&-10&30&-42&0&28
\end{pmatrix},\qquad
 H_{12}=\begin{pmatrix}
5&0&-4&-1&-1&1&0\\
0&26&-14&-13&2&-3&2\\
-4&-14&27&9&-11&-5&-2\\
-1&-13&9&29&-3&-10&-11\\
-1&2&-11&-3&13&-1&1\\
1&-3&-5&-10&-1&18&0\\
0&2&-2&-11&1&0&10
\end{pmatrix}.
\]}
The leading principal minors, in increasing order of size, are
\begin{align*}
 4H_{10}:\quad &4,\ 344,\ 14038,\ 1955320,\ 112908488,\ 341035076,\ 827875978,\\
 H_{12}:\quad &5,\ 130,\ 2114,\ 46955,\ 257589,\ 1371565,\ 0.
\end{align*}
Thus the first matrix is positive definite. In the second matrix the
leading \(6\times6\) block is positive definite and its final Schur
complement is zero. This proves the required positivity.

For a coefficient check, multiply \eqref{eq:gram} by
\((c^4+x^4)(c^4+y^4)(x^4+y^4)\).
The resulting identity compares homogeneous polynomials of degree 24. The right side is the cyclic mean of \((x^4+y^4)g_{10}+g_{12}\).
Expanding the two displayed matrices gives the same 46 nonzero ordered
monomial coefficients on both sides. The source archive includes the
rational entries in \texttt{certificate/gram.json} and a standard-library
Python verifier, \texttt{certificate/verify.py}, which performs this expansion
and checks both Gram matrices by exact symmetric elimination.


{\small
\begin{thebibliography}{99}
\bibitem{friedlandso}
S.~Friedland and W.~So, On the product of matrix exponentials,
\emph{Linear Algebra and its Applications} 196 (1994), 193--205.
\href{https://doi.org/10.1016/0024-3795(94)90324-7}{DOI}.

\bibitem{carlenlieb}
E.~A.~Carlen and E.~H.~Lieb, Some trace inequalities for exponential and
logarithmic functions, \emph{Bulletin of Mathematical Sciences} 9 (2019), 1950008.
\href{https://doi.org/10.1142/S1664360719500082}{DOI}.

\bibitem{dinhle}
T.~H.~Dinh and A.~V.~Le, Positive log-spectral remainders for the
Araki--Lieb--Thirring inequality, \emph{Linear Algebra and its Applications}
753 (2027), 509--523. \href{https://doi.org/10.1016/j.laa.2026.10.013}{DOI}.

\bibitem{kumarmeka}
R.~Kumar and R.~Meka, A non-commutative binomial theorem, extensions,
and applications, 2026.
\href{https://arxiv.org/abs/2611.33774v1}{arXiv:2611.33774v1}.

\bibitem{haegele}
D.~H\"agele, On the lower bound of the refined Bessis--Moussa--Villani
conjecture: proof of the cases \(S_{6,3}\) and \(S_{7,3}\) for \(3\times3\)
matrices, 2026. \href{https://arxiv.org/abs/2611.00129v1}{arXiv:2611.00129v1}.

\bibitem{omega}
The Omega Institute, Refined BMV lower bounds with three spectral values,
2026. \href{https://github.com/the-omega-institute/trureturing/pull/32830}{Public proof release}.
The theorem used here is
\href{https://github.com/the-omega-institute/trureturing/blob/687878cf845802aba2692eeb304cb960d1306431/D5/S3/Quantum/Analysis/RefinedBMVThreeSpectrumCertificate.lean\#L47-L56}
{\texttt{three\_spectrum\_product}} at the pinned commit.

\bibitem{omegatracial}
The Omega Institute, Tracial refined BMV product bound, 2026.
\href{https://github.com/the-omega-institute/trureturing/blob/08c565e8a376c29fea17dcd31f4c5e4403d3e191/D5/S3/Quantum/Analysis/RefinedBMV/Tracial/Bound.lean\#L517-L544}
{\texttt{productTrace\_ge\_wordMean} and \texttt{wordMean\_three\_trace\_gap}}.

\bibitem{counter}
H.~Cha and J.~Lee, One-parameter counterexamples to the refined
Bessis--Moussa--Villani conjecture, 2026.
\href{https://arxiv.org/abs/2603.19927v6}{arXiv:2603.19927v6}.

\bibitem{furuichi}
S.~Furuichi, K.~Kuriyama and K.~Yanagi, Trace inequalities for products
of matrices, \emph{Linear Algebra Appl.} 430 (2009), 2271--2276.
\href{https://doi.org/10.1016/j.laa.2008.12.003}{DOI}.

\bibitem{mazhang}
H.~Ma and W.~Zhang, H\"agele's \((3,3)\) refined BMV lower bound in all
dimensions, 2026, Corollary 4.
\href{https://doi.org/10.5281/zenodo.24578015}{doi:10.5281/zenodo.24578015}.

\bibitem{omega4spec}
The Omega Institute, Four-copy refined BMV lower bound for singular
three-value spectra, 2026. \href{https://github.com/the-omega-institute/trureturing/pull/34058}{Release 34058};
\href{https://github.com/the-omega-institute/trureturing/blob/175d60210464f3665876c2c6848f6b82af5bdab7/D5/S3/Quantum/Analysis/RefinedBMV/SingularFourth/ZeroSpectrumProduct.lean\#L37-L47}{\texttt{product\_bound\_scaled\_zero\_spectrum}}.

\bibitem{pei}
Y.~R.~Pei, Sharp commutator remainders for refined BMV word means,
version 1, December 9, 2026.
\href{https://doi.org/10.5281/zenodo.25027821}{doi:10.5281/zenodo.25027821}.

\bibitem{peiv2}
Y.~R.~Pei, Sharp commutator remainders for refined BMV word means,
version 2, December 10, 2026.
\href{https://doi.org/10.5281/zenodo.25041835}{doi:10.5281/zenodo.25041835}.

\bibitem{kernel43}
The Omega Institute, Cubic walk kernels and the four-three product
comparison, 2026.
\href{https://github.com/the-omega-institute/trureturing/blob/2cdbfaa0198324078d1c56b8babdc1e37471855c/D5/S3/Quantum/Analysis/RefinedBMVKernel.lean\#L73-L137}{Cauchy kernels} and
\href{https://github.com/the-omega-institute/trureturing/blob/2cdbfaa0198324078d1c56b8babdc1e37471855c/D5/S3/Quantum/Analysis/RefinedBMV43.lean\#L233-L244}{\texttt{E43\_all}}.

\bibitem{dlv}
T.~H.~Dinh, C.~T.~Le and T.~D.~Vuong, Positive planar measures for
spectral pinching and the corrected BMV conjecture, 2026.
\href{https://arxiv.org/abs/2610.31851v1}{arXiv:2610.31851v1}.

\bibitem{dhl}
T.~H.~Dinh, M.~T.~Ho and C.~T.~Le, The corrected BMV conjecture and
centrality in finite von Neumann algebras, 2026.
\href{https://arxiv.org/abs/2612.04952v1}{arXiv:2612.04952v1}.

\bibitem{liebseiringer}
E.~H.~Lieb and R.~Seiringer, Equivalent forms of the Bessis--Moussa--Villani
conjecture, \emph{J. Stat. Phys.} 115 (2004), 185--190.
\href{https://arxiv.org/abs/math-ph/0210027}{arXiv:math-ph/0210027}.

\bibitem{stahl}
H.~R.~Stahl, Proof of the BMV conjecture, \emph{Acta Math.} 211 (2013),
255--290. \href{https://doi.org/10.1007/s11511-013-0104-z}{DOI}.

\bibitem{grouped43}
The Omega Institute, Grouped four-three trace comparison, 2026.
\href{https://github.com/the-omega-institute/trureturing/blob/52646cda60a0f47f66de335100d3425c0624385c/D5/S3/Quantum/Analysis/RefinedBMV/GroupedFourThree.lean\#L245-L249}{\texttt{grouped43\_all}};
\href{https://github.com/the-omega-institute/trureturing/blob/52646cda60a0f47f66de335100d3425c0624385c/D5/S3/Quantum/Analysis/RefinedBMV43.lean\#L74-L83}{word normalization}.

\bibitem{product44}
The Omega Institute, Four-four refined BMV product comparison, 2026.
\href{https://github.com/the-omega-institute/trureturing/blob/2cdbfaa0198324078d1c56b8babdc1e37471855c/D5/S3/Quantum/Analysis/RefinedBMV44.lean\#L464-L470}{\texttt{product\_bound44}}.
\end{thebibliography}}
\end{document}